\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Finite-fold representations in three algebraic integers},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Finite-fold representations\\in three algebraic integers}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real algebraic extension of
the rationals over whose integers one three-variable equation
represents every computably enumerable set of ordinary inputs.
Each input has only finitely many witnesses when a program
reports membership at most once.
Two tests using the simplest cubic fields separate the inputs,
and a sum of two roots records both tests in one coordinate.
A genus-four curve limits the unwanted extensions, while an
effective unit equation lets us reject them one at a time.
The polynomial has degree 94 in the unknowns and every input
admits local integral points but no ordinary integer point.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The number of unknowns depends on where the witnesses may
lie. Sun and Xie~\cite[Theorem~1.1]{SX} give representations
with five ordinary integers, or with three integers and
one nonnegative integer. Shlapentokh~\cite{Sh103} studied
Diophantine definitions in extensions of totally real fields.
Ganz~\cite[Theorem~5.2(3)]{Ganz103} constructs a computable
algebraic field with decidable root set and a complete
problem for systems of quadratics in three variables.
Here we study the actual set of solutions to one equation
in a ring of algebraic integers. We do not resolve the
three- or four-variable problem over \(\Z\).

\begin{definition}
Fix a computable enumeration of programs and write \(W_j(e)\)
for the set of distinct nonnegative integers printed by program
\(j\) on input \(e\). Repetitions are ignored and
\(\mathbb N\) includes zero. Work in a fixed computable
algebraic closure of \(\Q\). A field has \emph{effective
Northcott} if one can list all its elements up to any given
rational bound on absolute multiplicative Weil height \(H\).
\end{definition}

A single cubic extension chosen for one input might give
points at many others. Even a single old point on the base
curve might acquire new lifts at infinitely many stages.
We solve the first problem by using two tests that cannot
gain points together at one step. We solve the second by
forcing a ramified prime to exceed a height bound.
The input enters through \(m=3000+(j+e)^2+j\).
Once the program is fixed no auxiliary prime has to be
found to write the equation for a new input.

\begin{restated}{th:direct118}

There is a computable infinite totally real algebraic extension
\(L/\Q\) with effective Northcott and decidable membership
in \(L\) and \(\mathcal O_L\). All its finite subfields have
degree a power of three. There are explicit integer polynomials
\(P_r(m,\mathbf x)\) for \(r\ge3\), with \(r\) unknowns, and
a quadratic polynomial \(m=m(j,e)\) on \(\mathbb N^2\),
with the following properties.
\begin{enumerate}
\item Write \(W_j(e)\) for the distinct nonnegative outputs
of program \(j\) on input \(e\), and \(V_r(j,e)\) for
the zeros of \(P_r(m(j,e),\cdot)\) in \(\mathcal O_L^r\).
Then
\[
 \begin{aligned}
    V_r(j,e)\ne\varnothing&\ \Longleftrightarrow\ W_j(e)\ne\varnothing,\\
    \#V_r(j,e)<\infty &\ \Longleftrightarrow\ \#W_j(e)<\infty.
 \end{aligned}
\]
Each output produces a nonempty finite set of new solutions
which can be computed on seeing the output. These sets
partition the solutions. Their sizes need not be one.
\item The degrees in the unknowns are \(94\) for \(r=3\)
and \(148\) for \(r\ge4\). For every integer \(m\ge3000\)
the fibre is geometrically integral. Every integral point
over \(\mathcal O_L\) is smooth. At every prime \(p\) there
is a point in \(\Z_p^r\) smooth over \(\Q_p\), and there
is a smooth real point. There is no point in \(\Z^r\).
\item For every computably enumerable \(A\subseteq\mathbb N\)
one can fix \(j\) so that the polynomial with input \(e\)
represents \(A\) over \(\mathcal O_L\) with only finitely
many witnesses at each input. The same ring and each of
the arities three and four work for every \(A\).
\end{enumerate}
\end{restated}

\begin{figure}[ht]
\centering
\(\begin{tikzcd}[column sep=large,row sep=small]
& (u{,}a)\colon F_2(m{,}u{,}a)=0 \arrow[dr] &\\
m \arrow[ur] \arrow[dr] &&(u{,}v{,}a+2b)\\
& (v{,}b)\colon F_3(m{,}v{,}b)=0 \arrow[ur]&
\end{tikzcd}\)
\caption{For three unknowns the two tests share only the
parameter. Reduction at two separates all nine candidate sums.}
\end{figure}
Shanks~\cite{Shanks118} introduced the cubic fields that
supply the labels. The classification of coincident fields
reported by Hoshi~\cite{Hoshi118} lets us use consecutive
integers from 3000 onward. The finiteness argument below
uses Faltings' theorem~\cite{Faltings101} and Siegel's
theorem~\cite{ABP}, with the effective unit estimates of
Gy\H ory and Yu~\cite{GY36} for the actual searches.
\section{Triples of conjugates and heights}

We first isolate the finiteness input. It guarantees that
a search by rejection terminates. No bound on the number
of rejections will be needed.

\begin{lemma}\label{lem:triples117f}
Let \(C\) be a smooth projective geometrically integral
curve of genus at least four over a number field \(B\),
and fix an affine open with affine coordinates. Only
finitely many integral points of degree three over \(B\)
have a sum \(D\) of their three conjugates with
\(h^0(C_{\overline B},\mathcal O(D))=1\).
\end{lemma}
\begin{proof}
Pass to a fixed finite extension if needed to translate
\(\operatorname{Pic}^3 C\) to the Jacobian \(J\), keeping
the same triples of \(B\)-conjugates. Write
\(\pi:C^{(3)}\to W_3\subset J\) for the Abel map.
On the locus in question the complete linear system
consists of just \(D\), so the fibre is a point.
For a reduced divisor \(P_1+P_2+P_3\), the image of
the differential is spanned by the three evaluations
of regular differentials at the \(P_i\), viewed as
vectors in \(T_0J=H^0(C,\Omega^1)^*\) after choices
of local parameters. This follows by differentiating
the three Abel integrals separately over \(\mathbb C\).
The vectors are independent here by Riemann--Roch.

By Faltings' Mordell--Lang theorem~\cite{Faltings101}
the closure of the images of our triples is a finite
union of translates of abelian subvarieties. Work with
an irreducible component \(A+c\) of positive dimension
\(r\). It is covered densely by the indicated images.
Above its general point the fibre is a single reduced
triple with \(h^0=1\), since the complementary conditions
are closed under the proper Abel map. There is consequently
a unique dominating component of its inverse image and
a rational inverse there, by generic degree one in
characteristic zero.

Suppose \(r\ge2\). Since \(r\le3<\dim J\), the annihilator
\(V\) of \(T_0A\) in \(H^0(C,\Omega^1)\) is nonzero.
The case
\(r=3\) is impossible: then \(W_3=A+c\), whereas differences
of elements of \(W_3\) contain \(C-C\), which generates
\(J\). Thus \(r=2\) and \(\dim V\ge2\).
The differential of the rational inverse at general points
shows that \(T_0A\) lies in the span of the three evaluations.
Their restrictions to \(V\) therefore span at most a line.
The linear system \(V\), after removal of its fixed divisor,
defines a nonconstant map from \(C\) to a projective space.
Except for the finitely many base points, the three points
must all have the same image. Such triples form a family
of dimension at most one because the map has finite fibres.
Allowing some members of the triple to be fixed base points
does not increase this bound. This contradicts \(r=2\).

For \(r=1\) use the rational inverse to pull symmetric
polynomials in the affine coordinates back to the elliptic
translate. Some such polynomial with rational coefficients
is nonconstant there. Indeed the coefficients of the product
of the three linear polynomials
\(V_0+\sum_{\nu}V_\nu x_\nu(P_i)\) in independent variables
\(V_\nu\) determine the unordered triple by factorisation.
At the indicated triples these coefficients are integral.
Pass to a number field defining the translate and the
rational inverse. A nonconstant coefficient is a rational
function on a smooth projective curve of genus one and has
a pole. Siegel's theorem~\cite[\S1]{ABP} gives only finitely
many points with integral value outside its poles. For
clarity, the function defines a finite morphism to the
projective line. The coordinate ring above the affine
line is finite over the polynomial ring in this function,
so integral values give integral affine coordinates after
inverting a fixed finite set of primes. This justifies
the application of Siegel's theorem. The finitely many
points excluded from the rational inverse add only finitely
many triples with \(h^0=1\). This excludes all positive
dimensional components and proves the lemma.
\end{proof}

\subsection{Excluding new elements of small height}

Let \(F/D\) be a finite Galois extension of number fields
with group \(S_3\) or \(C_3\). Suppose the rational prime
\(q_n\) is unramified in \(D\) and at every place above it
the relative inertia group is generated by a transposition
in the first case and is the full group in the second.
For \(\alpha\in F\setminus D\) put \(d=[D(\alpha):D]\).
We claim
\begin{equation}\label{eq:height116}
                 q_n\le 2^{d(d-1)} H(\alpha)^{2d(d-1)},
                      \qquad 2\le d\le6 ,
\end{equation}
where \(H\) is absolute multiplicative height.
At each such place the conjugates of inertia generate
the full group. Inertia cannot act trivially on all
embeddings of the nontrivial intermediate field
\(D(\alpha)\) over \(D\), as the kernel of this action
is normal. Thus every such place
divides the relative discriminant, whose absolute norm is
at least \(q_n^{[D:\Q]}\).

For completeness put \(T=D(\alpha)\) and let \(\mathfrak b\)
be the denominator ideal of \(\alpha\) there. The lattice
generated over \(\mathcal O_D\) by \(1,\alpha,\ldots,\alpha^{d-1}\)
lies in \(\mathfrak b^{-(d-1)}\). Comparing local determinants
bounds the norm of the relative discriminant of \(T/D\)
by the absolute norm of the discriminant of this power basis
times \((\mathrm N\mathfrak b)^{2(d-1)}\).
For conjugates \(x,y\) at any embedding use
\(|x-y|\le2\max(1,|x|)\max(1,|y|)\) in the Vandermonde product.
The resulting archimedean factors and the denominator norm
give the right side of \eqref{eq:height116} raised to
\([D:\Q]\). This proves the bound.

In a fixed number field the height search is effective.
An element of degree \(k\) with height at most \(B\)
has primitive minimal polynomial with coefficients bounded
by \(2^k B^k\), by expanding the product of linear factors
and using the definition of height. Enumerate up to the
degree of the field, test membership by number field
arithmetic and compare heights as real algebraic numbers.
An upper bound for the height of a proposed element can
likewise be computed from its minimal polynomial.
\section[Direct representations in three variables]{A direct polynomial parameter and three integral unknowns}
\label{sec:direct118}

In the auxiliary construction of \cite[Section 618]{Comp118} a computation selects a prime
for each instance. Here the input itself enters the equation.
The ring is fixed throughout the representation of all programs.

\begin{theorem}\label{th:direct118}
There is a computable infinite totally real algebraic extension
\(L/\Q\) with effective Northcott and decidable membership
in \(L\) and \(\mathcal O_L\). All its finite subfields have
degree a power of three. There are explicit integer polynomials
\(P_r(m,\mathbf x)\) for \(r\ge3\), with \(r\) unknowns, and
a quadratic polynomial \(m=m(j,e)\) on \(\mathbb N^2\),
with the following properties.
\begin{enumerate}
\item Write \(W_j(e)\) for the distinct nonnegative outputs
of program \(j\) on input \(e\), and \(V_r(j,e)\) for
the zeros of \(P_r(m(j,e),\cdot)\) in \(\mathcal O_L^r\).
Then
\[
 \begin{aligned}
    V_r(j,e)\ne\varnothing&\ \Longleftrightarrow\ W_j(e)\ne\varnothing,\\
    \#V_r(j,e)<\infty &\ \Longleftrightarrow\ \#W_j(e)<\infty.
 \end{aligned}
\]
Each output produces a nonempty finite set of new solutions
which can be computed on seeing the output. These sets
partition the solutions. Their sizes need not be one.
\item The degrees in the unknowns are \(94\) for \(r=3\)
and \(148\) for \(r\ge4\). For every integer \(m\ge3000\)
the fibre is geometrically integral. Every integral point
over \(\mathcal O_L\) is smooth. At every prime \(p\) there
is a point in \(\Z_p^r\) smooth over \(\Q_p\), and there
is a smooth real point. There is no point in \(\Z^r\).
\item For every computably enumerable \(A\subseteq\mathbb N\)
one can fix \(j\) so that the polynomial with input \(e\)
represents \(A\) over \(\mathcal O_L\) with only finitely
many witnesses at each input. The same ring and each of
the arities three and four work for every \(A\).
\end{enumerate}
\end{theorem}

The input parameters \(j,e\) are ordinary nonnegative integers.
We do not assert that the formula defines \(\Z\) in the
extension. We also do not require smoothness at all geometric
points. This distinction permits us to combine two cubic
roots in a single coordinate.

\subsection{The two projections of a fixed curve}

Use
\[
       D(T)=T^3+T,\qquad C:\quad Z^3=(Z+1)(2Z+1)D(T).
\]
\begin{lemma}\label{lem:fixed118}
The integral points of \(C\) over any number field \(B\)
can be listed effectively. Only finitely many cubic extensions
of \(B\) in a fixed algebraic closure add an integral point
with \(T\notin B\).
\end{lemma}
\begin{proof}
Both \(Z+1\) and \(2Z+1\) are units. Use
\(2(Z+1)-(2Z+1)=1\) and the effective unit equation
of Gy\H ory and Yu~\cite[Theorem~1]{GY36}, then solve the
cubic in \(T\). In particular over \(\Z\) the only point is
\((0,0)\).

The closure in \(\mathbb P^1_T\times\mathbb P^1_Z\) is the
fibre product of \(D\) and \(Z^3/((Z+1)(2Z+1))\).
Their branch values are respectively
\(\{\infty,\pm 2i/(3\sqrt3)\}\) and
\(\{0,\pm\sqrt{27}/2\}\), by differentiation.
The sets are disjoint, so the closure is smooth. The cubic
in \(Z\) is Eisenstein at \(T=0\) over the algebraic
closure of the constants. Thus the curve is geometrically
integral of bidegree \((3,3)\) and genus four. Its canonical
embedding is the Segre embedding by adjunction.

Take the triple of conjugates of a new integral point over
\(B\). By Lemma~\ref{lem:triples117f}, only finitely many
such triples have a zero-dimensional complete linear system.
Otherwise Riemann--Roch gives at least two independent
canonical sections vanishing on the triple. The three
points are collinear. Their line lies on the Segre quadric
and belongs to one of its rulings. Hence \(T\in B\) or
\(Z\in B\). When \(Z\in B\), the same unit equation gives
only finitely many choices of \(Z\), each leaving at most
three choices for \(T\). A new point determines its cubic
field. This proves the claim.
\end{proof}

\subsection{Two tests for each ordinary integer}

Set \(N=2970=2\cdot3^3\cdot5\cdot11\).
Use the simplest cubic of Shanks~\cite{Shanks118}
\[
       f_m(U)=U^3-mU^2-(m+3)U-1,\qquad m\ge3000.
\]
The only possible rational roots are \(1,-1\), neither
of which is a root. Its discriminant is
\((m^2+3m+9)^2\), so its splitting field \(K_m\) is a
totally real cyclic cubic. By Okazaki's classification
as given by Hoshi~\cite{Hoshi118}, in the range \(m\ge3000\)
the fields \(K_m\) are pairwise distinct. We use only this
pairwise assertion. We do not require joint linear
disjointness of all the \(K_m\)'s.

For \(c=2,3\) set
\begin{equation}\label{eq:tag118}
 \begin{aligned}
 H_c(m,x)&=f_m(Nx+N\sqrt{-c})\,f_m(Nx-N\sqrt{-c}),\\
 T_c(m,x)&=N^3 H_c(m,x),\qquad
 d_c(m,x)=H_c(m,x)(1+N^6 H_c(m,x)^2),\\
 F_c(m,x,y)&=y^3-(Ny+1)(2Ny+1)d_c(m,x).
 \end{aligned}
\end{equation}
These polynomials have integer coefficients. The equation
\(F_c=0\) is that of \(C\) at \(T=T_c,\ Z=Ny\).
Conversely if \(x\) is integral and the indicated point of
\(C\) is integral, then \(y=Z/N\) is integral since \(Z^3\)
is divisible by \(N^3\). The real roots \(\rho_i\) of \(f_m\)
give
\[
 H_c(m,x)=\prod_{i=1}^3 ((Nx-\rho_i)^2+cN^2)>1
 \qquad (x\in\mathbb R).
\]
In particular neither test has an integral solution over
\(\Q\).

For every totally real number field \(B\) we can compute
\emph{all} successful ordinary labels \(m\ge3000\) together
with all pairs \((x,y)\in\mathcal O_B^2\) for each test.
List the integral points of \(C\). Take a rational \(R\ge1\)
larger than every absolute value of their \(T\)-coordinates
under every embedding. For a lift, \(|Nx-\rho_i|\le\sqrt R\)
at each embedding. The three roots include both signs,
by their sum \(m>0\) and their pairwise product sum
\(-(m+3)\). Hence \(|Nx|\le\sqrt R\), \(|\rho_i|\le2\sqrt R\)
and \(m\le6\sqrt R\). This gives a finite lattice search
in the Minkowski embedding. The bounds hold in every
totally real extension for lifts of these old points.
In particular they give an effective absolute multiplicative
height bound for \(x\).

\subsection{Choosing which test can acquire a point}

Let \(B\) be the field already constructed and \(M\) its
normal closure. Inductively \(M\) is a direct compositum
of \(S_3\)-splitting fields, each with a prime \(r_s>13\)
where its quadratic subfield ramifies and all earlier
fields are unramified. Start with \(B=M=\Q\).
Given \(m,c\) and a finite list \(I\) of ordinary labels
different from \(m\), we construct a single step with
the following properties.
\begin{enumerate}
\item Test \(c\) acquires a new pair at \(m\), whose first
coordinate is a sum of two ordinary integer squares.
\item The other test acquires no pair at any label.
Test \(c\) acquires no pair at any label in \(I\).
\end{enumerate}

For each \(l\in I\) choose a different large prime \(q\)
with the following properties, writing \(c'\) for the
other member of \(\{2,3\}\).
\begin{equation}\label{eq:prime118}
 \begin{gathered}
 q\text{ splits completely in }M K_m,\qquad
 q\text{ is inert in }K_l,\\
 \left(\frac{-1}q\right)=-1,\qquad
 \left(\frac{-c}q\right)=1,\qquad
 \left(\frac{-c'}q\right)=-1 .
 \end{gathered}
\end{equation}
If \(I\) is empty choose one prime omitting the inertness
condition. Avoid the discriminants of \(f_m\), the specified
\(f_l\), and \(H_c(m,X)\). This last polynomial is separable,
since the two translates of the three distinct real roots
lie on disjoint horizontal lines. Avoid also its value at
zero, \(6N\), and all previous auxiliary primes.

To see compatibility, the group of \(K_mK_l/\Q\) is \(C_3^2\).
The square classes \(-1,-2,-3\) are independent. Their
multiquadratic extension has no quadratic field in common
with \(M\). Indeed every nonempty product of sign characters
ramifies at the private prime for its last factor. The
abelianisation of the group of \(M\) has exponent two.
Thus \(M\) has trivial intersection with the compositum
of the indicated abelian fields, and Chebotarev~\cite{Cheb51}
gives the primes. We choose a separate prime for each \(l\).

At each such \(q\), \(T_c(m,X)\) has a simple nonzero root
modulo \(q\). Lift so that \(q\Vert T_c(m,x)\).
For the other test no ordinary integer \(k\ge3000\)
can have \(T_{c'}(k,x')=0\bmod q\) for \(x'\in\mathbb F_q\).
Such a root would give a root of \(f_k\) in
\(\mathbb F_{q^2}\setminus\mathbb F_q\). An irreducible
quadratic factor of a cubic would give a separable
factorisation of type \((1,2)\), inconsistent with the
square discriminant in odd characteristic. This argument
also excludes the case of a repeated root. For the specified
\(l\), the test \(c\) has no such root either, since \(f_l\)
is irreducible modulo \(q\).

\begin{example}
At the initial field \(\Q\), take \(m=3000\) and \(I=\{3001\}\).
For the two tests, respectively, the following data give
the required local separations.
\[
\begin{array}{c|r|c|c|r|r}
c&q&\text{roots of }f_m\bmod q&\sqrt{-c}\bmod q&
x&T_c(m,x)\bmod q^2\\ \hline
2&83&19,29,47&9&11&5644\\
3&439&2,146,218&96&15&172966
\end{array}
\]
In both rows \(f_{3001}\) has no root modulo \(q\).
The final residues are \(68\cdot83\) and \(394\cdot439\).
Here \(x\) specifies a congruence only. The tests at later
steps must also respect the previously constructed fields.
\end{example}

\paragraph{A large transposition prime.}
Put \(d(X)=D(T_c(m,X))\). The polynomial
\(4d(X)^2-27\) has only simple roots. Indeed at any such
root the value of \(T_c\) is a 5-adic unit because
\(D(T_c)=\pm\sqrt{27}/2\), and \(D'(T_c)\ne0\)
by the branch values above. In \(u=NX\), the product
\(f_m(u+N\sqrt{-c})f_m(u-N\sqrt{-c})\) is monic of
degree six with integral coefficients and has negative
5-adic valuation there. Thus \(u\) has negative valuation.
The leading term \(6u^5\) in its derivative strictly
dominates all the others. The chain rule proves simplicity.

At step \(s\), take a prime \(r_s\) unramified in \(M\)
and different from all current \(q\)'s and primes of \(6N\).
Require
\[
 r_s>\max(2^{120s},2^{30}R^{60}),\qquad
                 r_s\Vert4d(x)^2-27.
\]
There are arbitrarily large primes at which the polynomial
has a simple nonzero root, by complete splitting in its
splitting field and exclusion of finitely many primes.
Its value at zero is nonzero. Choose the desired lift
modulo \(r_s^2\). All prescribed residues of \(x\) modulo
the auxiliary prime squares are units. Each is a sum of
two squares there. Over the residue field of odd order the
sets of squares and of the given residue minus squares
intersect by their sizes. At least one summand has a unit
square root, so the representation lifts. Apply the Chinese
remainder theorem to the two roots separately and use
their sum of squares as \(x\).

Write \(d=d(x)\). The polynomial
\[
                 Z^3-(Z+1)(2Z+1)d
\]
is Eisenstein at every chosen \(q\). Its discriminant
\(d^2(4d^2-27)\) is positive and has order one at \(r_s\).
Its splitting field \(S\) is totally real with group
\(S_3\), and inertia at \(r_s\) acts by a transposition.
It is disjoint from \(M\), since every nontrivial normal
subextension contains its ramified quadratic subfield.
Take the largest real root \(\alpha\), and try \(B'=B(\alpha)\).

\paragraph{A terminating rejection test.}
Reject if a new integral point of \(C\) over \(B'\) has
\(T\notin B\). This is a test of two computable finite lists.
On rejection start again with a larger transposition prime,
unramified also in all previously rejected splitting fields
at this step. The candidate cubic fields over \(B\) are
distinct because the new transposition prime ramifies in
the new cubic extension and was unramified in all the
previous ones. Lemma~\ref{lem:fixed118} implies termination.
Accept \(B'\) and use \(MS\) as its normal closure.

Old integral points of \(C\) cannot acquire new lifts.
Indeed any such \(x'\) has height at most \(R\), and
\eqref{eq:height116}, with \(r_s\) in place of \(q_n\),
excludes every element of \(MS\setminus M\) of that height.
Also \(B'\cap M=B\) by disjointness. The second coordinate
of an old lift is already specified by \(Z\).

Now every new pair lies over a new integral point
\((T,Z)\) with \(T\in B\) and \(B(Z)=B'\).
At each chosen \(q\) the old field splits completely
and the new cubic extension is totally ramified by
Eisenstein. Hence the local cubic for \(Z\) remains
irreducible and gives a ramified extension. This forces
\(D(T)=0\bmod q\) at the chosen place. Otherwise a unit
discriminant would give unramified roots, while a repeated
root would leave a simple root lifting by Hensel's lemma.
Indeed a triple root for a unit \(v=D(T)\) would require
\(4v^2=27\) and \(4v^2+9v=0\), impossible here.
Since \(-1\) is a nonsquare we have \(T=0\bmod q\).
The residue field is still \(\mathbb F_q\), so the exclusions
following \eqref{eq:prime118} apply even if the first
coordinate of the new pair is outside \(B\). The chosen
\(x\) and \(\alpha/N\) give the required new pair. This
proves both properties of the step.

\subsection{Activation of an input}

Use
\[
                    m(j,e)=3000+(j+e)^2+j
\]
for \(j,e\in\mathbb N\). This is injective, since the
largest square at most \(m-3000\) recovers \(j+e\).
Dovetail all programs on all inputs, serving every
distinct triple \((j,e,\text{output})\) once, with a
computable ordering and no starvation. Infinitely many
triples occur. For each triple first use the step with
\(c=2\), then with \(c=3\), both at \(m=m(j,e)\).
At each step take \(I\) to consist of \emph{all} labels
already passing the other test, except \(m\). Recompute it
between the two steps. Its finiteness and effectivity were
proved above.

Initially neither test holds at any label. At either step
only \(m\) can acquire new simultaneous pairs, since the
other test is unchanged and all its other successful
labels are protected. By the end of the two steps \(m\)
has acquired at least one new simultaneous pair. This
holds for repeated requests at \(m\) too. Every list at
each finite layer is computable and finite. Thus the
simultaneous pairs at a label are partitioned into
nonempty finite sets, one per distinct output there.

Let \(L\) be the union of the accepted \(B\)'s. All finite
subfields have degree a power of three. For any height
limit, \eqref{eq:height116} and the growth of \(r_s\)
give a computable stage beyond which no element of that
height enters the normal closures. Intersection with
each later nonnormal layer adds no old elements, by
\(B'\cap M=B\) at every step. This proves effective
Northcott by finite number field enumeration, and decides
membership by taking a bound for the height of the proposed
element. Integrality can then be tested by the minimal
polynomial. Every actual solution appears at a finite layer.

\subsection{A monic equation in three or more unknowns}

For \(r=3\) use \(x=u_1\), and for \(r\ge4\) put
\(x=\sum_{i=1}^{r-2}u_i^2\). Write \(v\) for the
first coordinate of test 3. Use the equation
\begin{equation}\label{eq:prod118}
  P_r(m,\mathbf u,v,z)=
    \prod_{\substack{F_2(m,x,a)=0\\ F_3(m,v,b)=0}}
                                  (z-a-2b)=0 ,
\end{equation}
taking all nine pairs with multiplicities. Symmetry in
the two sets of roots gives integer coefficients.
At integral arguments of the first coordinates both monic
cubics reduce to \(y^3-1\) at any place above two, since
\(2\mid N\) and \(H_c\equiv1\bmod2\). This polynomial
is separable. Equality \(a+2b=a'+2b'\) first gives equal
reductions of \(a,a'\), forcing \(a=a'\), and then \(b=b'\).
Thus the nine sums are distinct. An integral root in a
number field determines a unique pair. Each component is
fixed by every automorphism over that field and is integral
by monicity. This proves recovery over \(L\) and smoothness
at each integral root by the derivative in \(z\).
It also excludes ordinary integer solutions, since they
would yield integer solutions of both tests.

For \(r\ge4\) a prescribed first coordinate of test 2 at
each request is a sum of two squares by construction. Thus
each request still gives new solutions. For a fixed \(x\)
the old real bound also bounds every \(u_i\) at every real
embedding by \(\sqrt{|x|}\) in that embedding. In particular
\(|u_i|\le R^{1/4}\le R\) at every embedding, so the
same height estimate forbids new decompositions of old
coordinates at any later step. This proves (i). Taking a program printing a single
symbol just when its input is enumerated into \(A\) proves
(iii).

For geometric integrality, work over algebraically closed
constants of characteristic zero. On either side the cubic
is Eisenstein at a simple factor of \(H_c\), since
\(d_c=H_c(1+N^6H_c^2)\). For the sum of squares this
follows as well by setting \(u_i=0\) for \(i>1\).
The polynomial \(H_2(m,u_1^2)\) has simple roots since
the roots of \(H_2(m,X)\) are simple and nonzero.
The two covers have disjoint variable sets, so their
product is integral. It has generic degree nine over the
first coordinates by monicity. The nine sums are distinct
generically, as witnessed at integral coordinates. Thus
the indicated linear combination is primitive in the
generic extension, and \eqref{eq:prod118} is absolutely
irreducible.

To compute the degree, scale all unknowns by a large real
number \(s\) along a general real direction. The quantities
\(d_2,d_3\) grow with respective degrees \(a_0,b_0\)
equal to \(18,18\) or \(36,18\). In each cubic two roots
stay bounded, tending to the distinct roots of
\((Ny+1)(2Ny+1)\), and the third is asymptotic to
\(2N^2 d_c\), by the sum of the roots. Four factors of
\eqref{eq:prod118} have order \(s\), three have order
\(s^{a_0}\), and two have order \(s^{b_0}\). When the
two large terms have equal degree their leading coefficients
are positive and add. The total degree is \(4+3a_0+2b_0\).
The same count holds with \(m\) included among the variables
by taking a general direction in the larger space.

\subsection{Smooth local points for every label}

Real points exist with first coordinates zero since both
cubics then have real roots. The same integral specialisation
of the first coordinates works at \(p\mid N\). In this case
\(F_c(m,0,1)\equiv0\bmod N\) and the derivative in \(y\)
is \(3\bmod N\). Thus the simple root criterion applies
unless \(p=3\), when the value has order at least three
and the derivative order one. Hensel's lemma applies there
as well.

For \(p\nmid N\) it suffices, for each \(c\), to find
a residue \(x\) where the cubic has a root and nonzero
discriminant. Indeed when a sum of squares is required
any residue is a sum of two squares modulo \(p\). Lift
the first coordinates to ordinary integers, and then
use Hensel's lemma on the two cubics. The separation of
the sums at integral first coordinates holds in every
characteristic-zero completion. Thus the resulting point
is smooth over \(\Q_p\), even if its reduction on the
combined equation is singular.

For \(p>5000\), the cubic over
\(\overline{\mathbb F}_p(x)\) has no root. A root would
be a polynomial by monicity. Each of \(Ny+1,2Ny+1\)
would divide \(y^3\) and be coprime to \(y\), hence be
constant, whereas \(d_c\) has degree eighteen. Thus the
curve is geometrically integral. Its bidegree is \((18,3)\)
and the genus of the normalisation is at most \(34\).
There are at most three geometric points above infinity
in \(x\). The discriminant
\(d_c^2(4N^6d_c^2-27)\) vanishes at at most \(54\)
finite arguments, each with at most three preimages.
The Hasse--Weil bound gives
\[
                     p+1-68\sqrt p>165,
\]
leaving a required residue.

Here are details for reproducing the finite check below
that cutoff. For each of the 665 primes \(p\le5000\)
not dividing \(N\), form the set
\[
  A_p=\{d=y^3/((Ny+1)(2Ny+1)): y\in\mathbb F_p,\
      (Ny+1)(2Ny+1)\ne0,\ d(4N^6d^2-27)\ne0\}.
\]
For \(c=2,3\) and each \(m=0,\ldots,p-1\) test
\(x=0,\ldots,\min(14,p-1)\) in increasing order for
\(d_c(m,x)\in A_p\). Every search succeeds. There are
\(4\,658\,824\) trials including the successes, and the
largest first successful residue is 14. The script
\path{verification118/direct118.py} implements these loops.
One may dispense with this numerical check by replacing
\(N\) in the construction by \((5000!)^3\). The proofs then use
only the Hensel and large-prime cases. This completes
the proof of Theorem~\ref{th:direct118}.

\begin{corollary}\label{cor:direct118}
Over this one ring, integral existence in the displayed
families is undecidable even on a promise of finitely many
solutions. Infinitude is \(\Pi^0_2\)-complete and finiteness
is \(\Sigma^0_2\)-complete. For three and four unknowns these
claims hold at the same degrees, with only the ordinary
integer label varying.
\end{corollary}
\begin{proof}
The first assertion follows by taking a program that prints
once on halting. Infinitude has a universal-existential
description by enumerating distinct solutions in the
computable ring. Conversely, for any computable relation
\(R(e,i,t)\), output \(k\) once witnesses \(t\) have been
found for every \(i\le k\). There are infinitely many
outputs exactly when \(\forall i\,\exists t\,R(e,i,t)\).
For finiteness take complements.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}